\documentclass[12pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[mathscr]{euscript}
\usepackage[margin=30mm,headheight=15pt,a4paper]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Banach spaces with the scalar-plus-nuclear property},pdfauthor={Antonio Acuaviva},linktoc=all}
\makeatletter
\renewcommand*\l@section{\@tocline{1}{8pt}{1pc}{}{}}
\renewcommand*\l@subsection{\@tocline{2}{0pt}{3pc}{}{}}
\makeatother
\usepackage{enumitem}
\usepackage[nameinlink,noabbrev]{cleveref}
\Crefformat{equation}{#2\textup{(#1)}#3}
\Crefname{enumi}{Case}{Cases}
\creflabelformat{enumi}{#2#1#3}
\setlist[enumerate,1]{label=\textup{(\roman*)},ref=\textup{(\roman*)},leftmargin=2.25em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\B}{\mathscr B}
\newcommand{\K}{\mathscr K}
\newcommand{\N}{\mathcal N}
\newcommand{\A}{\mathscr A}
\newcommand{\F}{\mathscr F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\{0,1\}^{\mathbb N}}
\newcommand{\field}{\mathbb K}
\newcommand{\runinhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\ellh}[1]{\ell_2^{#1}}
\newcommand{\linf}[1]{L_\infty^{#1}}
\newcommand{\pair}[3]{\langle #1,#2\rangle_{#3}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\cfrak}{\mathfrak c}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spn}{span}
\allowdisplaybreaks[2]
\title[The scalar-plus-nuclear property]{Banach spaces with the scalar-plus-nuclear property}
\author{Antonio Acuaviva}
\address[A.~Acuaviva]{School of Mathematical Sciences, Charles Carter Building,\newline
Lancaster University, Lancaster LA1~4YX, United Kingdom}
\email{\href{mailto:ahacua@gmail.com}{ahacua@gmail.com}}
\date{18 December 2026}
\subjclass[2020]{Primary 46B28, 47B10. Secondary 46B20, 46H10, 47L10}
\keywords{Few operators, nuclear operator, Schur property, absolutely summing operator, approximation property}
\begin{document}
\begin{abstract}
We construct an infinite-dimensional separable Banach space $X$ with the Schur property such that every operator on $X$ is the sum of a scalar multiple of the identity and a nuclear operator. In particular, every compact operator on $X$ is nuclear, although $X$ fails the compact approximation property. We also study the powers of the ideal of compact operators on such spaces and determine the number of algebraic two-sided ideals in $\B(E)$ for every separable infinite-dimensional Banach space $E$.
\end{abstract}
\maketitle

\vspace{-\baselineskip}
\begin{quotation}
\small\noindent\textsc{AI statement.}\enspace
The proof presented here was found by Astra~6.3. I thought others might like to see the argument, so I am sharing it as it stands.
\par\medskip
\end{quotation}

\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}
The search for Banach spaces with few operators has played a central role in the development of the structure theory of Banach spaces. One of the guiding questions in this direction was formulated by Lindenstrauss \cite[Question~1]{Lindenstrauss1976} in 1976. Does there exist an infinite-dimensional Banach space $X$ on which every bounded linear operator is of the form $\lambda I_X+K$, where $\lambda$ is a scalar and $K$ is compact?

A major breakthrough came from a seemingly unrelated problem. In their landmark paper, Gowers and Maurey gave a negative answer to the unconditional basic sequence problem~\cite{GowersMaurey1993}. Their construction yielded the first example of a hereditarily indecomposable Banach space and, with it, a space $X$ on which every operator is of the form $\lambda I_X+S$, where $S$ is strictly singular. Their work gave rise to a rich theory of hereditarily indecomposable spaces. Building on these ideas, Gowers \cite{Gowers1996} solved the Schr\"oder--Bernstein problem in the negative, and Gowers and Maurey~\cite{GowersMaurey1997} constructed a new prime Banach space.

The remarkable solution of the scalar-plus-compact problem by Argyros and Haydon \cite[Theorems~7.4 and~8.11]{ArgyrosHaydon2011} came almost two decades later. They constructed a hereditarily indecomposable Banach space on which every strictly singular operator is compact. Their construction has in turn led to a wealth of results on Banach spaces with prescribed Calkin algebras. For instance, Motakis \cite[Theorem~A]{Motakis2024} adapted their methods to realise $C(M)$ isometrically as a Calkin algebra $\B(X)/\K(X)$ for every compact metric space $M$. Taking $M$ to be a singleton brings us back to the scalar-plus-compact problem.

How much further can one go? On any Banach space $X$ we have the identity operator $I_X$ and, by the Hahn--Banach theorem, rank-one operators. Since $\B(X)$ is complete, we can also form absolutely convergent series of rank-one operators. In this way we obtain all operators of the form $\lambda I_X+N$, where $\lambda$ is a scalar and $N$ is nuclear. Must an infinite-dimensional Banach space admit any others? As we shall see, it need not.

Wark~\cite[Introduction]{Wark1997} discusses this question in connection with a theorem of Barnes~\cite[Theorem~1]{Barnes1996}. Every Banach algebra of operators on $X$ containing the finite-rank operators must contain all nuclear operators, even if the algebra carries a norm other than the operator norm.

Commenting on the solution of the scalar-plus-compact problem, Gowers \cite{Gowers2009} remarked that if the Argyros--Haydon space was already ``the ultimate space'', then a space with the scalar-plus-nuclear property would be ``beyond ultimate''. Zs\'ak~\cite[Section~6]{Zsak2018} also posed the question at the end of his survey of the Argyros--Haydon construction.

On such a space every compact operator would be nuclear. This brings us to the second question on Lindenstrauss's list \cite[Question~2]{Lindenstrauss1976}, which he attributes to Grothendieck. Are there infinite-dimensional Banach spaces $E$ and $F$ such that every compact operator from $E$ to $F$ is nuclear?

Pisier \cite[Theorems~3.2 and~3.7]{Pisier1983} constructed separable infinite-dimensional Banach spaces $P$ on which the operator norm and the nuclear norm are equivalent on the finite-rank operators. By completeness in the nuclear norm, every approximable operator on $P$ is therefore nuclear. John \cite{John1990} answered Grothendieck's question by showing that every compact operator from $P$ to $P^*$ is nuclear. As Pisier observed in \cite[Remark~4.6]{Pisier1983}, $P$ and $P^*$ are never isomorphic.

More recently, Aznay and Chabbabi \cite[Theorem~1.1]{AznayChabbabi2026} constructed a Banach space $X$ on which every compact operator is approximable, although $X$ fails the compact approximation property. Their space admits a non-compact operator $T$ such that $T^2$ is approximable. In particular, it fails the scalar-plus-compact property.

We say that $X$ has the \emph{scalar-plus-nuclear property} if
\[
       \B(X)=\field I_X+\N(X),
\]
where $\field$ is the scalar field and $\N(X)$ denotes the ideal of nuclear operators on $X$. Our main result is the following.

\begin{theorem}
\leavevmode\phantomsection\label{thm:main}%
There exists an infinite-dimensional separable Banach space $X$ with the Schur property and the scalar-plus-nuclear property. Moreover, both $X$ and $X^*$ have cotype two.
\end{theorem}

Pisier \cite[Remark~4.6]{Pisier1983} also asked whether there are infinite-dimensional Banach spaces $E$ and $F$ such that every bounded operator from $E$ to $F$ is nuclear. Wark~\cite[Introduction]{Wark1997} asked for this to hold in both directions. Our construction gives a family of such spaces.

\begin{theorem}\label{thm:family}
There is a family $(X_\alpha)_{\alpha\in\D}$ of spaces as in \Cref{thm:main} such that
\[
     \B(X_\alpha,X_\beta)=\N(X_\alpha,X_\beta)
              \qquad(\alpha\ne\beta).
\]
\end{theorem}

Both theorems hold over the real and complex fields. Of course, the spaces in \Cref{thm:family} are pairwise non-isomorphic since an isomorphism between infinite-dimensional spaces cannot be compact.

If a Banach space $E$ has a Schauder basis, the partial sum projections form a bounded left approximate identity for $\K(E)$. By Cohen's factorisation theorem \cite{Cohen1959}, every compact operator on $E$ is then a product of two compact operators. In particular, $\K(E)^2=\K(E)$ for $E=c_0$, for $E=\ell_p$ $(1\le p<\infty)$ and for the Argyros--Haydon space \cite[proof of Theorem~3.5]{ArgyrosHaydon2011}.

For each of the spaces $X$ constructed here, we show in \Cref{thm:powers} that the algebraic powers of $\N(X)=\K(X)$ satisfy
\[
    \N(X)\supsetneq\N(X)^2\supsetneq\N(X)^3\supsetneq\cdots,
    \qquad \dim(\N(X)^r/\N(X)^{r+1})=\cfrak=2^{\aleph_0}\quad(r\ge1).
\]

\runinhead{Idea of the proof and organisation}
The main step in the proof of \Cref{thm:main} is to find, for each $T\in\B(X)$, a scalar $\lambda$ such that $T-\lambda I_X$ is absolutely $2$-summing. We need to bound $\sum_{i=1}^d\|(T-\lambda I_X)Le_i\|^2$ uniformly over all $d$ and all contractions $L\colon\ellh d\to X$, with the same $\lambda$ throughout.

We use the finite-dimensional spaces of Aznay and Chabbabi \cite[Lemma~7.1]{AznayChabbabi2026}, recalled in \Cref{sec:prelim}. In their trace argument \cite[proof of Proposition~8.3]{AznayChabbabi2026} they pair a fixed $L$ successively with isometries $J_j$ having mutually orthogonal ranges in a Hilbert space. For a compact operator $K$ one has $\|KJ_j\|\to0$, which allows them to estimate $KL$. This is where compactness enters their argument.

For an arbitrary operator $T$ we repeat the same map $D=L+JU$, where $J$ is the inclusion of a Euclidean summand and $U$ is an isometry into it. The vectors $TDe_i$ are then fixed as we pass to the limit. To extend the lift across each quotient we test $TD$ against functionals vanishing on the graph $G=\ran D$. By \Cref{lem:lift} we can choose the lift to vanish on $G$ as well. The trace argument now bounds $\sum_{i=1}^d\dist(TDe_i,G)^2$ uniformly, as we show in \Cref{cor:graph}.

Taking $L=0$ and varying $U$ gives a scalar on each Euclidean summand. For general $L$ we use two isometries with orthogonal ranges. A vector close to both graphs must be small, so the two distance estimates give the bound we need. In \Cref{prop:summing} we pass to a limit of the scalars obtained on successive summands. The cotype estimates and \Cref{prop:nuclear} complete the proof in \Cref{sec:principal}.

In \Cref{sec:family} we prove \Cref{thm:family} by carrying out the construction along a binary tree. Between distinct branches the restriction on the functionals disappears, so every operator is itself absolutely $2$-summing. In \Cref{sec:conseq} we study consequences of the scalar-plus-nuclear property which are independent of the construction.

\section{Notation and preliminary results}\label{sec:prelim}
By an operator we mean a bounded linear operator. For Banach spaces $E$ and $F$, we denote by $\B(E,F)$ the space of operators from $E$ to $F$. We use $\F$, $\A$, $\K$ and $\N$ for the finite-rank, approximable, compact and nuclear operators, respectively. An operator is \emph{approximable} if it belongs to the norm closure of the finite-rank operators. We omit the second space if $E=F$. We write $B_E$ for the closed unit ball of $E$.

For $f\in E^*$ and $y\in F$, let $(f\otimes y)x=f(x)y$ for $x\in E$. An operator $S\colon E\to F$ is \emph{nuclear} if
\[
 S=\sum_{i=1}^\infty f_i\otimes y_i,\qquad
          \sum_{i=1}^\infty\|f_i\|\|y_i\|<\infty .
\]
The infimum of the latter sums over all such series is the nuclear norm $\nu(S)$. We use the completeness of $\N(E,F)$ in this norm. In particular, we allow infinite series even when $S$ has finite rank.

For $d\in\mathbb N$ and a Banach space $E$, the norm on $\ell_2^d(E)$ is given by
\[
 \|(x_i)_{i=1}^d\|_{\ell_2^d(E)}
       =\Big(\sum_{i=1}^d\|x_i\|^2\Big)^{1/2}.
\]
We denote by $\pi_2(S)$ the absolutely $2$-summing norm of $S\colon E\to F$. Thus
\[
 \pi_2(S)=\sup\left\{
  \Big(\sum_{i=1}^d\|SLe_i\|^2\Big)^{1/2}
       \colon d\in\mathbb N,\ L\in B_{\B(\ellh d,E)}
                  \right\},
\]
where $(e_i)_{i=1}^d$ is the unit vector basis of $\ellh d$. Indeed, $\|L\|$ is the weak $\ell_2$-norm of $(Le_i)_{i=1}^d$. On operators between Hilbert spaces, $\pi_2$ coincides with the Hilbert--Schmidt norm.

\runinhead{The finite-dimensional spaces}
Until we consider complexifications, all spaces are real. For $1\le p\le\infty$ let $L_p^N$ denote $\R^N$ with the $L_p$-norm for the uniform probability measure. We use the pairing
\[
    \pair{x}{y}{N}=\frac1N\sum_{t=1}^N x_ty_t
\]
both for the duality between $L_1^N$ and $\linf N$ and for the inner product on $L_2^N$. Write $V_p$ for a subspace $V$ of $\R^N$ with the norm induced by $L_p^N$. The following is the part of \cite[Lemma~7.1]{AznayChabbabi2026} that we shall use.

\begin{lemma}[Aznay and Chabbabi]
\leavevmode\phantomsection\label{lem:AC}%
There exist $\kappa>0$ and $M\ge1$ with the following properties. At step $j$, after the previous choices have been made, we may prescribe $d_j\in\mathbb N$ and choose $N_j$, an orthogonal decomposition
\[
     L_2^{N_j}=W_j\oplus_2 H_j\oplus_2 R_j
\]
and a surjective linear isometry $I_j\colon\ellh{d_j}\to H_j$. Let $V_j=W_j\oplus H_j$ and $S_j=H_j\oplus R_j$. The choices can be made so that the following hold.
\begin{enumerate}
\item\label{it:kashin} For $z\in V_j\cup S_j$, we have $\|z\|_1\ge\kappa\|z\|_2$.
\item\label{it:extension} If $i<j$, every operator of either of the forms
\[
       (S_j)_1\longrightarrow (R_i)_\infty,\qquad
       (V_j)_1\longrightarrow (V_i)_\infty
\]
extends to $L_1^{N_j}$ with values in the same space and with norm at most $M$ times its norm.
\item\label{it:gaussian} Let $r_{jt}$ denote the $t$-th row of $I_j$. Along any subsequence on which $d_j=d$, we have
\[
 \lim_j\frac1{N_j}\sum_{t=1}^{N_j}\phi(r_{jt})=\E[\phi(g)]
\]
for every positively homogeneous Lipschitz function $\phi\colon\R^d\to\R$, where $g$ is a standard Gaussian vector in $\R^d$.
\end{enumerate}
\end{lemma}

For \Cref{lem:AC}\labelcref{it:gaussian} we have used the estimate in \cite[(7.2)]{AznayChabbabi2026}, which is uniform over all such functions with Lipschitz constant at most one. Rescaling gives the stated convergence.

We write $I_j^*$ for the Hilbert space adjoint with respect to the pairing above, so $I_j^*y=N_j^{-1}\sum_{t=1}^{N_j}y_t r_{jt}$. In particular,
\[
 \|I_j^*y\|_2\le\|y\|_2\le\|y\|_\infty .
\]
We reserve $I_E$ for the identity operator on a space $E$. The two extension properties in \Cref{lem:AC}\labelcref{it:extension} will be used in different directions. The first allows us to lift functionals through the preceding steps. The second allows us to extend the resulting operator through all the subsequent steps.

\section[Proof of \Cref*{thm:main}]{Proof of \texorpdfstring{\Cref{thm:main}}{Theorem \getrefnumber{thm:main}}}\label{sec:principal}
We work over the real field until the end of the proof. At each stage we first add a Euclidean summand and then take a finite succession of quotients. The quotient construction follows Pisier \cite[proof of Theorem~2.2]{Pisier1983} and Aznay and Chabbabi \cite[(7.6)]{AznayChabbabi2026}. It imposes the relations needed for the trace estimate. The Euclidean summands will allow us to identify the scalar part of an operator.

\subsection{Construction of the space}\label{sec:construction}
Choose $\eta>0$ so small that
\[
       \theta=\frac{2\eta}{\kappa}
       \quad\text{satisfies}\quad (1+M)\theta\le\frac12.
\]
There are two operations. The first replaces a finite-dimensional space $E$ by $E\oplus_1 H$, where $H$ is a finite-dimensional Hilbert space. In the second we choose $D_j\colon\ellh{d_j}\to E$ of norm at most two. With $d_j$ fixed, choose the data at step $j$ of \Cref{lem:AC} and define
\[
  A_j=\eta D_j I_j^*|_{V_j}\colon (V_j)_1\to E.
\]
By \Cref{lem:AC}\labelcref{it:kashin}, $\|A_j\|\le\theta$. We use Kislyakov's construction \cite[Lemma~1]{Kislyakov1981} to replace $E$ by the quotient
\begin{equation}\label{eq:quot}
  E^+= (E\oplus_1 L_1^{N_j})/\{(A_jv,-v)\colon v\in V_j\}.
\end{equation}
We call this operation the $j$-th quotient step. We identify $E$ with a subspace of $E^+$ via $x\mapsto[x,0]$. This is an isometry since
\[
   \|[x,y]\|=\inf_{v\in V_j}\big(\|x-A_jv\|+\|y+v\|_1\big)
\]
and $\|A_j\|\le1$. The contraction $C_j\colon L_1^{N_j}\to E^+$ given by $C_jy=[0,y]$ satisfies
\[
 C_j|_{V_j}=A_j,\qquad C_jW_j=\{0\},\qquad C_j I_j=\eta D_j .
\]
We shall repeatedly use the following consequence of \Cref{eq:quot}. Given operators $Y\colon E\to Z$ and $P\colon L_1^{N_j}\to Z$, the map
\[
     [x,y]\longmapsto Yx+Py
\]
is well defined if and only if $P|_{V_j}=YA_j$. In this case its norm is $\max\{\|Y\|,\|P\|\}$, by the definition of the quotient norm.

We now specify the operators $D_j$. Start with $E_1=\{0\}$. Suppose that $E_n$ and the lists of operators from stages $1,\ldots,n-1$ have been chosen. At stage $n$ first form
\[
       E_n\oplus_1 H^{(n)},\qquad H^{(n)}=\ellh{2n},
\]
and denote the inclusion of $H^{(n)}$ by $J_n$. Consider the operators
\begin{equation}\label{eq:graph}
   D=L+J_n U\colon\ellh d\longrightarrow E_n\oplus_1 H^{(n)},
\end{equation}
where $1\le d\le2n$, $L\colon\ellh d\to E_n$ is a contraction and $U\colon\ellh d\to H^{(n)}$ is an isometry. In particular,
\begin{equation}\label{eq:graphnorm}
        \|Dh\|=\|Lh\|+\|h\|_2\qquad(h\in\ellh d).
\end{equation}
We call $\ran D$ the \emph{graph} of the pair $(L,U)$. For each $d$ choose a countable dense set of such pairs in the operator norm. List the corresponding operators $D$ for all these dimensions, recording the pair and its stage of origin. In the same list include, for each $1\le d\le n$, a countable dense subset of the unit ball of $\B(\ellh d,E_n)$. These additional contractions will be used to prove cotype two for $X^*$ and to treat operators between distinct spaces.

Run through the lists from stages $1,\ldots,n$ in order, performing a quotient step for each of the first $n$ entries of each list. At each step take the next index $j$ and compose the listed operator with the isometric inclusion of its target into the current space to obtain $D_j$. Denote the resulting space by $E_{n+1}$. An entry in position $k$ on the list from stage $s$ thus occurs at every stage $n\ge\max\{k,s\}$, with the same values each time.

Let $X$ be the completion of $\bigcup_{n=1}^\infty E_n$. Then $X$ is separable and contains an isometric copy of $\ellh m$ for every $m\in\mathbb N$.

In \Cref{sec:family} several spaces will be constructed using a common sequence of choices from \Cref{lem:AC}. We therefore allow the quotient indices for a given space to form any strictly increasing subsequence, provided that the prescribed dimensions agree. We say that the remaining indices are \emph{skipped} in the construction of this space.

The next lemma is a special case of a theorem of Bourgain and Pisier \cite[Theorem~1.6]{BourgainPisier1983}. Indeed, each individual step is a $\theta$-admissible embedding in their terminology. We give a direct proof to show where the strict inequality $\theta<1$ enters.

\begin{lemma}
\leavevmode\phantomsection\label{lem:schur}%
The space $X$ has the Schur property.
\end{lemma}
\begin{proof}
Both operations are of the form $(E\oplus_1 Z)/\{(Av,-v)\colon v\in V\}$, with $\|A\|\le\theta<1$. For the first one take $V=\{0\}$. Every $f\in B_{E^*}$ has an extension of norm at most one whose composition with the coordinate map from $Z$ has norm at most $\theta$. Indeed, extend $fA$ to $Z$ by the Hahn--Banach theorem.

Suppose that $(x_k)_{k=1}^\infty$ is a normalised weakly null sequence in $X$. For each fixed finite-dimensional stage $E$ we have $\dist(x_k,E)\ge1/3$ for all sufficiently large $k$. Otherwise we can pass to a subsequence and choose $z_k\in E$ with $\|x_k-z_k\|<1/3$ and $z_k\to z$ in norm. Then $\|z\|\ge2/3$, whereas $x_k-z_k$ converges weakly to $-z$, giving $\|z\|\le1/3$.

Let $f\in B_{E^*}$ and take such a $k$. Choose a later stage $P$ and $y\in P$ with $\|x_k-y\|<(1-\theta)/16$. Then $\dist(y,E)>1/4$. Iterating the extension above gives $f_0\in B_{P^*}$ extending $f$ whose composition with each intervening coordinate map has norm at most $\theta$. Choose $g\in B_{P^*}$ vanishing on $E$ with $g(y)=\dist(y,E)$. Both
\[
                     f_0\pm(1-\theta)g
\]
have norm at most one. Indeed, on $E$ both agree with $f$. On composing with any intervening coordinate map the norm is at most $\theta+(1-\theta)=1$, since each coordinate map is a contraction. The quotient norm formula now gives the bound at each successive step. One choice of sign gives modulus at least $(1-\theta)/4$ at $y$.

Starting with the zero functional on $E_1$ and repeating this argument with increasing indices and stages, we obtain compatible functionals which extend by continuity to a single functional in $B_{X^*}$. Its modulus is at least $3(1-\theta)/16$ on a subsequence of $(x_k)_{k=1}^\infty$, a contradiction.
\end{proof}

\subsection{Lifting functionals}\label{sec:lift}
Fix an index $j$ of \Cref{lem:AC}. Denote by $P_j^-$ the space obtained immediately before the quotient with index $j$. If that index is skipped, take the space just before the first quotient with index greater than $j$. Thus every quotient used in constructing $P_j^-$ has index less than $j$.

Following Aznay and Chabbabi \cite[Lemma~8.1]{AznayChabbabi2026}, we lift an operator $F$ through $I_j^*$. When $D_j$ is a graph operator and $FD_j=0$, we need the lift $Y^0$ to vanish on $\ran D_j$, so that we can extend it by zero on the new coordinate space. The identity $I_j^*Y^0=F$ alone gives only $I_j^*Y^0D_j=0$. We impose the stronger condition when we add the Euclidean summand used to define $D_j$.

\begin{lemma}
\leavevmode\phantomsection\label{lem:lift}%
Let $d=d_j$ and let $F\colon P_j^-\to\ellh d$ have coordinate functionals $(f_a)_{a=1}^d$ satisfying $\sum_{a=1}^d\|f_a\|^2\le1$. There is an operator $Y^0\colon P_j^-\to(V_j)_\infty$ such that
\[
        I_j^*Y^0=F,\qquad \|Y^0\|\le B,\qquad B=(2M+2)/\kappa.
\]
If $j$ is used for a graph $D_j=L+J_nU$ as in \Cref{eq:graph} and $FD_j=0$, then we can choose $Y^0$ such that $Y^0D_j=0$.
\end{lemma}

\begin{proof}
Fix $j$. Starting with the zero map on $E_1$, we construct compatible lifts $Y$ on the successive spaces $E$ forming $P_j^-$, with $I_j^*Y=F|_E$. We keep the bound $B_0=2M/\kappa$ throughout unless we impose the condition $Y^0D_j=0$. In that case we allow the bound to increase from $B_0$ to $B$ when we add $H^{(n)}$.

Suppose first that we pass from $E$ to $E\oplus_1 H$, and denote the inclusion of $H$ by $J$. For any subspace $H'\subseteq H$ there is a lift $Z\colon H'\to(V_j)_\infty$ of $FJ|_{H'}$ of norm at most $1/\kappa$. To see this, take an orthonormal basis $(b_l)_{l=1}^s$ of $H'$ and extend the functionals
\[
       y\longmapsto\langle I_j^*y,FJb_l\rangle
       \qquad(y\in (S_j)_1)
\]
to $L_1^{N_j}$ with norms at most $\|FJb_l\|_2/\kappa$, using \Cref{lem:AC}\labelcref{it:kashin}. Their representing vectors $z_l\in\linf{N_j}$ belong to $V_j$, since the functionals vanish on $R_j$. Evaluation at $I_jh$ gives $I_j^*z_l=FJb_l$. Set $Zb_l=z_l$. By the Cauchy--Schwarz inequality,
\[
  \|Z\|^2\le\sum_{l=1}^s\|z_l\|_\infty^2
    \le\kappa^{-2}\sum_{a=1}^d\sum_{l=1}^s|f_a(Jb_l)|^2
    \le\kappa^{-2}\sum_{a=1}^d\|f_a\|^2 .
\]
When no vanishing condition is imposed at this step we take $H'=H$ and extend $Y$ by $x+Jh\mapsto Yx+Zh$. Since the sum is an $\ell_1$-sum, the bound for the lift is unchanged.

Suppose now that $D_j=L+J_nU$, that $FD_j=0$ and that we are adding $H^{(n)}$. Let $Y$ be the lift on $E_n$ and take $H'=(U\ellh d)^\perp$ in $H^{(n)}$. Define the extension by
\[
     x+J_n(Uh+k)\longmapsto Y(x-Lh)+Zk
       \quad(x\in E_n,\ h\in\ellh d,\ k\in H').
\]
The identity $FJ_nU=-FL$ gives the prescribed coordinates. The extension vanishes on $\ran D_j$. Its restriction to $H^{(n)}$ has norm at most $B_0+1/\kappa$, since both $\|h\|_2$ and $\|k\|_2$ are bounded by $\|Uh+k\|_2$. The same bound holds on the $\ell_1$-sum and is at most $B$. This increase in the bound occurs only once.

It remains to extend $Y\colon E\to(V_j)_\infty$ over a quotient step $i<j$. Write $b$ for the current bound, either $B_0$ or $B$. By \Cref{eq:quot} it suffices to find $Z\colon L_1^{N_i}\to(V_j)_\infty$ satisfying
\begin{equation}\label{eq:glue}
       Z|_{V_i}=YA_i,\qquad I_j^*Z=FC_i,\qquad\|Z\|\le b .
\end{equation}
Regard $Z$ as taking values in $\linf{N_j}$. We construct its adjoint with respect to the normalised pairings. The second equality in \Cref{eq:glue}, together with the condition $\ran Z\subseteq V_j$, determines this adjoint on $S_j=H_j\oplus R_j$. For $y\in (S_j)_1$ define $p(y)\in\linf{N_i}$ by
\[
    \pair{p(y)}z{N_i}=\langle I_j^*y,FC_i z\rangle
                     \qquad(z\in L_1^{N_i}).
\]
Since $\|F\|\le1$ and $C_i$ is a contraction, \Cref{lem:AC}\labelcref{it:kashin} gives $\|p\|\le1/\kappa$. Also $p|_{R_j}=0$. To check compatibility with the first equality in \Cref{eq:glue}, take $v\in V_i$. Since $YA_i v\in V_j$ and $y\in S_j$, only their $H_j$-components contribute to the pairing, so
\[
 \pair{p(y)}v{N_i}=\langle I_j^*y,FA_i v\rangle=\langle I_j^*y,I_j^*YA_i v\rangle=\pair y{YA_i v}{N_j}.
\]
We first extend the prescription on $V_i$ alone. For each normalised coordinate vector $y=N_je_t$ of $L_1^{N_j}$, extend $v\mapsto\pair y{YA_i v}{N_j}$ from $(V_i)_1$ to $L_1^{N_i}$ with norm at most $\theta b$. Sending these basis vectors to the representing vectors of the extensions gives an operator $p_0\colon L_1^{N_j}\to\linf{N_i}$ of norm at most $\theta b$. The two prescriptions agree on $V_i$ for $y\in S_j$, so
\[
          (p-p_0|_{S_j})[S_j]\subseteq V_i^\perp=R_i .
\]
By the first extension in \Cref{lem:AC}\labelcref{it:extension}, this difference extends to an operator $p_1\colon L_1^{N_j}\to(R_i)_\infty$ of norm at most $M(1/\kappa+\theta b)$. Consequently $\widetilde p=p_0+p_1$ extends $p$ and
\[
     \|\widetilde p\|\le M/\kappa+(1+M)\theta b\le b .
\]
Here $M/\kappa\le b/2$ and $(1+M)\theta\le1/2$. Since $p_1$ takes values in $R_i$, we still have $\pair{\widetilde p(y)}v{N_i}=\pair y{YA_i v}{N_j}$ for $y\in L_1^{N_j}$ and $v\in V_i$.

Define $Z$ by $\pair y{Zz}{N_j}=\pair{\widetilde p(y)}z{N_i}$. By duality $\|Z\|=\|\widetilde p\|\le b$, and $Z$ takes values in $V_j$ since $\widetilde p$ vanishes on $R_j$. Testing against $y=I_jh$ gives $I_j^*Z=FC_i$, and the preceding identity gives $Zv=YA_i v$ for $v\in V_i$. This proves \Cref{eq:glue}. The lift $[x,z]\mapsto Yx+Zz$ agrees with $Y$ on $E$, so it preserves any vanishing condition already imposed. This completes the induction.
\end{proof}

\subsection{The trace estimate}\label{sec:trace}
Let $X$ and $Y$ be constructed as in \Cref{sec:construction} using the same sequence of choices from \Cref{lem:AC}, possibly with different sets of indices. We allow $Y=X$. Fix an entry $D\colon\ellh d\to X$ on one of the lists for $X$.

We adapt the extension and trace arguments of Aznay and Chabbabi \cite[Lemma~8.2 and Proposition~8.3]{AznayChabbabi2026}. When $Y=X$ we use the vanishing condition in \Cref{lem:lift} to extend the lift across the quotient corresponding to $D$. If infinitely many occurrences of $D$ have indices skipped by $Y$, this condition is unnecessary.

\begin{lemma}\label{lem:trace}
Let $T\colon X\to Y$ and $F=(f_a)_{a=1}^d\colon Y\to\ellh d$ with $\sum_{a=1}^d\|f_a\|^2\le1$. Suppose that one of the following conditions holds.
\begin{enumerate}
 \item\label{it:same} $Y=X$, $D$ is an entry of the form \Cref{eq:graph} and $FD=0$.
 \item\label{it:other} Infinitely many of the indices at which $D$ occurs in the construction of $X$ are skipped in the construction of $Y$.
\end{enumerate}
Then $|\tr(FTD)|\le K\|T\|$, where $K=B/\eta$.
\end{lemma}
\begin{proof}
In \Cref{it:same} let $j$ run through the indices at which $D$ occurs, and in \Cref{it:other} restrict to those skipped by $Y$. For each such $j$ apply \Cref{lem:lift} to $F|_{P_j^-}$ in the construction of $Y$. We obtain a lift $Y^0$ of norm at most $B$. In \Cref{it:same} we choose it so that $Y^0D=0$. Then $Y^0A_j=0$ and the formula $[x,z]\mapsto Y^0x$ extends the lift over the quotient at $j$ without increasing its norm. In \Cref{it:other} there is no quotient at $j$ in the construction of $Y$.

We extend the resulting operator through all subsequent steps, keeping its range in $(V_j)_\infty$ and its norm at most $B$. On each new Hilbert summand we take the zero operator. At a quotient step $k>j$ write $Q$ for the extension obtained so far. By the second extension in \Cref{lem:AC}\labelcref{it:extension}, the operator
\[
      QA_k\colon (V_k)_1\longrightarrow(V_j)_\infty
\]
has an extension to $L_1^{N_k}$ of norm at most $M\theta B\le B$. By \Cref{eq:quot} this gives the desired extension over the quotient. Passing to the completion yields an operator $Y_j\colon Y\to(V_j)_\infty$ with $\|Y_j\|\le B$. We have
\begin{equation}\label{eq:pointwise}
            \lim_j I_j^*Y_jy=Fy \qquad(y\in Y).
\end{equation}
Indeed, each finite-dimensional stage of $Y$ is contained in $P_j^-$ for all sufficiently large $j$ in the chosen sequence. On that stage $I_j^*Y_j$ therefore agrees with $F$ eventually. Since $\|I_j^*Y_j\|\le B$, density gives \Cref{eq:pointwise} on $Y$.

We now use the coordinate map $C_j$ in the construction of $X$. The trace of $Y_jTC_j$ can be computed in two bases of $\R^{N_j}$. In the coordinate basis, $\|e_t\|_1=1/N_j$, so
\[
    |\tr(Y_jTC_j)|\le\sum_{t=1}^{N_j}\|Y_jTC_je_t\|_\infty
                 \le B\|T\|\sum_{t=1}^{N_j}\|e_t\|_1=B\|T\|.
\]
On the other hand the diagonal blocks corresponding to $W_j$ and $R_j$ are zero, since $C_jW_j=\{0\}$ and $\ran Y_j\subseteq R_j^\perp$. Computing the ordinary trace in an orthonormal basis of $L_2^{N_j}$ adapted to the decomposition in \Cref{lem:AC} gives
\[
    \tr(Y_jTC_j)=\tr(I_j^*Y_jTC_j I_j)
                      =\eta\tr(I_j^*Y_jTD).
\]
Here we used $C_j I_j=\eta D$. Since $D$ is the same at every repetition, the vectors $TDe_a$, $1\le a\le d$, are independent of $j$. Applying \Cref{eq:pointwise} to these vectors gives $\eta|\tr(FTD)|\le B\|T\|$.
\end{proof}

When $FD=0$, the coordinates of $F$ are functionals on $X/\ran D$. Taking the supremum over these functionals gives an estimate for the images of $TDe_a$ in this quotient. We extend the estimate from the listed pairs to all pairs $(L,U)$.

\begin{corollary}
\leavevmode\phantomsection\label{cor:graph}%
Let $D$ be as in \Cref{eq:graph}, put $G=\ran D$ and let $T\in\B(X)$. Then
\[
   \Big(\sum_{a=1}^d\dist(TDe_a,G)^2\Big)^{1/2}\le K\|T\|.
\]
\end{corollary}
\begin{proof}
For a listed pair $(L,U)$, take the supremum in \Cref{lem:trace}\labelcref{it:same} over the permitted $F$. The condition $FD=0$ means that each $f_a$ belongs to $G^\perp=(X/G)^*$. Thus the supremum is exactly the norm of $(TDe_a+G)_{a=1}^d$ in $\ell_2^d(X/G)$.

Fix $n,d$ and approximate an arbitrary pair by a sequence of listed pairs with associated operators $(D_l)_{l=1}^\infty$ converging to $D$. The ranges vary with $l$, but \Cref{eq:graphnorm} gives a uniform bound for the inverses on these ranges. Indeed, choose $D_l h_{la}$ nearest to $TD_l e_a$ in $\ran D_l$. Then $\|h_{la}\|_2\le\|D_l h_{la}\|\le2\|TD_l e_a\|$. Using $Dh_{la}$ as a candidate in $G$ gives
\[
 \dist(TDe_a,G)\le\dist(TD_l e_a,\ran D_l)
                    +\|D_l-D\|\big(\|T\|+\|h_{la}\|_2\big).
\]
The error tends to zero uniformly in $1\le a\le d$. Taking the $\ell_2$-norm over $a$ and letting $l\to\infty$ proves the estimate.
\end{proof}

\subsection{The scalar part of an operator}\label{sec:scalar}
We first use \Cref{cor:graph} with $L=0$. Coordinate subspaces of $H^{(n)}$ allow us to approximate the restriction of $T$ to this summand by a diagonal operator. Applying the same estimate to spans of pairwise sums of basis vectors then controls the variation of its diagonal entries. Throughout we use only the isometric inclusions $E_n\oplus_1 H^{(n)}\subseteq X$.

\begin{lemma}\label{lem:scalar}
Let $T\in\B(X)$ and $n\in\mathbb N$. There exists a scalar $\lambda_n$ with $|\lambda_n|\le2\|T\|$ such that
\[
    \Big(\sum_{i=1}^{2n}\|(T-\lambda_n I_X)J_ne_i\|^2\Big)^{1/2}
      \le 17K\|T\| .
\]
\end{lemma}
\begin{proof}
Write $m=2n$, $J=J_n$, $u_i=Je_i$ and $b=K\|T\|$. Apply \Cref{cor:graph} with $L=0$ and $U=I_{\ellh m}$. Choose a matrix $A=(a_{ki})_{k,i=1}^m$ by taking $JAe_i$ to be a nearest point to $Tu_i$ in $J\ellh m$. Then
\[
       \sum_{i=1}^m\|Tu_i-JAe_i\|^2\le b^2,
       \qquad \|Ae_i\|_2\le2\|T\|.
\]
For each non-empty $S\subseteq\{1,\ldots,m\}$ take $L=0$ and let $U$ be the corresponding coordinate inclusion. Writing $G_S=\spn\{u_i\colon i\in S\}$, we obtain
\[
 \Big(\sum_{i\in S}\sum_{k\notin S}|a_{ki}|^2\Big)^{1/2}
 =\Big(\sum_{i\in S}\dist(JAe_i,G_S)^2\Big)^{1/2}\le2b
\]
by the triangle inequality and \Cref{cor:graph}. The bound also holds for $S=\varnothing$. Average its square over all subsets. Each ordered pair $(i,k)$ with $i\ne k$ occurs with probability $1/4$, so $\sum_{i\ne k}|a_{ki}|^2\le16b^2$. Put $a_i=a_{ii}$ and $v_i=Tu_i-a_i u_i$. The errors $Tu_i-JAe_i$ and $JAe_i-a_i u_i$ have $\ell_2^m(X)$-norms at most $b$ and $4b$, respectively. Hence
\begin{equation}\label{eq:errors}
                   \Big(\sum_{i=1}^m\|v_i\|^2\Big)^{1/2}\le5b .
\end{equation}

Let $\mathcal P$ be any partition of $\{1,\ldots,m\}$ into pairs. Use \Cref{cor:graph} with $L=0$ and the isometry which sends the unit vector basis of $\ellh n$ to the vectors $(e_i+e_k)/\sqrt2$, $\{i,k\}\in\mathcal P$. Denote the span of the corresponding vectors $(u_i+u_k)/\sqrt2$ by $G_{\mathcal P}$. For $\{i,k\}\in\mathcal P$ we have
\[
 \dist\left(\frac{a_i u_i+a_k u_k}{\sqrt2},G_{\mathcal P}\right)
       =\frac{|a_i-a_k|}{2},
 \qquad
 \Big\|\frac{v_i+v_k}{\sqrt2}\Big\|^2\le\|v_i\|^2+\|v_k\|^2 .
\]
The equality follows from orthogonality in $J\ellh m$. The inequality uses only the triangle inequality in $X$. Applying \Cref{cor:graph} to the pairwise sums and using \Cref{eq:errors} gives
\[
      \frac12\Big(\sum_{\{i,k\}\in\mathcal P}|a_i-a_k|^2\Big)^{1/2}
            \le b+5b .
\]
Choose $\mathcal P$ uniformly among all partitions into pairs. Each unordered pair belongs to $\mathcal P$ with probability $1/(m-1)$. Averaging the squared inequality and taking $\lambda_n=m^{-1}\sum_{i=1}^m a_i$ gives
\[
  \sum_{i=1}^m|a_i-\lambda_n|^2
   =\frac1m\sum_{1\le i<k\le m}|a_i-a_k|^2
   \le \frac{m-1}{m}\,144b^2 .
\]
By \Cref{eq:errors} the required bound is therefore $5b+12b=17b$. Also $|\lambda_n|\le2\|T\|$ since $|a_i|\le2\|T\|$ for every $i$.
\end{proof}

The choice of $\lambda_n$ depends only on $T$ and the summand $H^{(n)}$. We now show that this scalar works for every contraction $L\colon\ellh d\to E_n$ with $d\le n$. Since $\dim H^{(n)}=2n$, we can pair $L$ with two isometries whose ranges are orthogonal.

\begin{proposition}\label{prop:summing}
For every $T\in\B(X)$ there exists a scalar $\lambda$ such that
\[
                \pi_2(T-\lambda I_X)\le90K\|T\| .
\]
\end{proposition}
\begin{proof}
For each $n$ choose $\lambda_n$ as in \Cref{lem:scalar}. Fix $d\le n$ and a contraction $L\colon\ellh d\to E_n$. Let $U_1,U_2\colon\ellh d\to\ellh{2n}$ be the inclusions onto the first and the last $d$ coordinates, respectively. Write
\[
       D_s=L+J_nU_s,\qquad G_s=\ran D_s\quad(s=1,2),
       \qquad x_i=(T-\lambda_n I_X)Le_i .
\]
Since $\lambda_n D_s e_i\in G_s$, we have
\[
 \dist(x_i,G_s)\le\dist(TD_se_i,G_s)+
                       \|(T-\lambda_n I_X)J_nU_s e_i\|.
\]
The vectors $U_s e_i$ are coordinate vectors, so \Cref{cor:graph} and \Cref{lem:scalar} give
\begin{equation}\label{eq:both}
       \Big(\sum_{i=1}^d\dist(x_i,G_s)^2\Big)^{1/2}
                          \le18K\|T\|\qquad(s=1,2).
\end{equation}

It remains to bound $\|x_i\|$ in terms of these two distances. If $z_s=D_s h_s$ for $s=1,2$, the norm on $E_n\oplus_1 H^{(n)}$ gives
\[
  \|z_1-z_2\|=\|L(h_1-h_2)\|
               +(\|h_1\|_2^2+\|h_2\|_2^2)^{1/2}
                  \ge\tfrac12\|z_1\| .
\]
In particular, for every $x\in X$,
\[
 \|x\|\le\|x-z_1\|+2\|z_1-z_2\|
         \le3\|x-z_1\|+2\|x-z_2\| .
\]
Taking infima over $z_1,z_2$ and applying \Cref{eq:both} yields
\[
        \Big(\sum_{i=1}^d\|(T-\lambda_n I_X)Le_i\|^2\Big)^{1/2}
                   \le90K\|T\|.
\]
The bound is independent of $d$ and $L$.

Since $|\lambda_n|\le2\|T\|$, choose a subsequence $(\lambda_{n_k})_{k=1}^\infty$ converging to $\lambda$. Now fix $d$ and a contraction $L\colon\ellh d\to X$ whose range lies in $\bigcup_{n=1}^\infty E_n$. Its $d$ columns lie in a common stage. Thus $\ran L\subseteq E_{n_k}$ and $d\le n_k$ for all sufficiently large $k$. Passing to the limit gives the same estimate with $\lambda$ in place of $\lambda_n$. Such contractions are dense in the unit ball of $\B(\ellh d,X)$, by approximating the columns and rescaling. Taking the supremum over $d$ and $L$ proves the proposition.
\end{proof}

\subsection{Cotype and nuclearity}\label{sec:nuclear}
It remains to pass from the absolute $2$-summability of $T-\lambda I_X$ to nuclearity. In view of \Cref{sec:family} we do this for operators into $X$ from an arbitrary space of cotype two.

We first verify the cotype estimates, since both the initial space and the quotient maps differ from those of Aznay and Chabbabi \cite[Section~9]{AznayChabbabi2026}. For $X$ we use the lifts from \Cref{lem:lift}. For $X^*$ we use the additional contractions in the lists of \Cref{sec:construction}, adapting the proof of \cite[Proposition~9.3]{AznayChabbabi2026}.

\begin{lemma}\label{lem:cotype}
Both $X$ and $X^*$ have cotype two.
\end{lemma}
\begin{proof}
Let $g=(g_a)_{a=1}^d$ be a standard Gaussian vector in $\R^d$. Fix $x_1,\ldots,x_d$ in $\bigcup_{n=1}^\infty E_n$ and $f_1,\ldots,f_d\in X^*$ with $\sum_{a=1}^d\|f_a\|^2\le1$. There are infinitely many quotient steps with $d_j=d$, since the entries of dimension $d$ recur. For each such $j$ with $x_1,\ldots,x_d\in P_j^-$, apply \Cref{lem:lift} to $F=(f_a)_{a=1}^d$ restricted to $P_j^-$. Write $y_{jt}(x)=(Y^0x)_t$. In the next two calculations $a$ runs from $1$ to $d$ and $t$ from $1$ to $N_j$. Since $I_j^*Y^0=F$ on $P_j^-$ and $\|y_{jt}\|\le B$,
\[
 \Big|\sum_a f_a(x_a)\Big|=\frac1{N_j}\Big|\sum_t y_{jt}\Big(\sum_a(r_{jt})_a x_a\Big)\Big|\le\frac B{N_j}\sum_t\Big\|\sum_a(r_{jt})_a x_a\Big\|.
\]
Apply \Cref{lem:AC}\labelcref{it:gaussian} to the positively homogeneous Lipschitz function $r\mapsto\|\sum_{a=1}^d r_ax_a\|$. Letting $j\to\infty$ and then taking the supremum over $(f_a)_{a=1}^d$ gives
\[
      \Big(\sum_{a=1}^d\|x_a\|^2\Big)^{1/2}
       \le B\,\E\Big[\Big\|\sum_{a=1}^d g_a x_a\Big\|\Big].
\]
By density this holds for all $x_1,\ldots,x_d\in X$.

For the dual estimate fix $f_1,\ldots,f_d\in X^*$ and one of the additional contractions $D\colon\ellh d\to E_n$. At each occurrence of $D$ we have $C_jI_j=\eta D$ and $\|C_je_t\|\le1/N_j$. Hence
\[
 \eta\Big|\sum_a f_a(De_a)\Big|=\Big|\sum_t\Big(\sum_a(r_{jt})_a f_a\Big)(C_je_t)\Big|\le\frac1{N_j}\sum_t\Big\|\sum_a(r_{jt})_a f_a\Big\|.
\]
By \Cref{lem:AC}\labelcref{it:gaussian} the right-hand side converges to $\E[\|\sum_{a=1}^d g_af_a\|]$. The resulting inequality holds for every contraction $D\colon\ellh d\to X$. Indeed, for fixed $d$ the lists contain a dense set of contractions into each $E_n$ with $n\ge d$, and the union of these spaces is dense in $X$. In particular we may take $De_a=x_a$ whenever $\sum_{a=1}^d\|x_a\|^2\le1$. Taking the supremum over these choices yields
\[
      \Big(\sum_{a=1}^d\|f_a\|^2\Big)^{1/2}
       \le\eta^{-1}\E\Big[\Big\|\sum_{a=1}^d g_a f_a\Big\|\Big].
\]
Neither $X$ nor $X^*$ contains the spaces $\ell_\infty^d$ uniformly. Otherwise the corresponding inequality applied to the images of the unit vectors would bound $\sqrt d$ by a fixed multiple of $\E[\max_{1\le a\le d}|g_a|]=O(\sqrt{\log(2d)})$. By the Maurey--Pisier theorem \cite[Theorem~1.1]{MaureyPisier1976} both spaces have finite cotype. Pisier \cite[Proposition~1.6(i)]{Pisier1983} then gives an upper bound for the Gaussian averages by a constant times the corresponding Rademacher averages. This proves cotype two for both spaces.
\end{proof}
To apply Pisier's dual factorisation theorem we need an estimate for $\pi_2(V^*)$ when $V$ maps a Hilbert space into $X$. We obtain it by applying \Cref{prop:summing} to finite-rank operators.

\begin{lemma}
\leavevmode\phantomsection\label{lem:dual}%
Let $Y$ be a space obtained by the construction of \Cref{sec:construction} and put $C=90K$. Then
\[
 \pi_2(Q)\le C\|Q\|\quad(Q\colon Y\to\ellh m),\qquad \pi_2(V^*)\le C\|V\|\quad(V\colon H\to Y,\ H\text{ Hilbert}).
\]
\end{lemma}
\begin{proof}
Every operator from a Hilbert space into $Y$ is compact. Indeed, every bounded sequence in a Hilbert space has a weakly convergent subsequence, and $Y$ has the Schur property by \Cref{lem:schur}. By Pietsch's domination theorem \cite[Theorem~4.2]{Pietsch1967}, every absolutely $2$-summing operator factors through a Hilbert space and is therefore compact if it takes values in $Y$.

Take an isometry $J\colon\ellh m\to Y$. By \Cref{prop:summing}, $JQ-\lambda I_Y$ is absolutely $2$-summing for some $\lambda$, and hence compact. Since $JQ$ has finite rank and $Y$ is infinite-dimensional, $\lambda=0$. Thus $\pi_2(Q)=\pi_2(JQ)\le C\|Q\|$.

For $f_1,\ldots,f_m\in Y^*$ put $Qy=(f_i(y))_{i=1}^m$. The weak $\ell_2$-norm of $(f_i)_{i=1}^m$ is $\|Q^*\|=\|Q\|$. As $(QV)^*e_i=V^*f_i$,
\[
 \Big(\sum_{i=1}^m\|V^*f_i\|^2\Big)^{1/2} =\|QV\|_{\HS}=\pi_2(QV)\le C\|Q\|\|V\|,
\]
which proves the second inequality.
\end{proof}
If $S=VA$ is a Pietsch factorisation of an absolutely $2$-summing operator into $Y$, compactness allows us to approximate $V$ in operator norm by finite-rank maps. We use \Cref{lem:dual} to show that the resulting products converge in nuclear norm.

\begin{proposition}\label{prop:nuclear}
Let $E$ have cotype two and let $Y$ be as in \Cref{lem:dual}. Every absolutely $2$-summing operator $S\colon E\to Y$ is nuclear, and $\nu(S)\le c\,\pi_2(S)$ for a constant $c$ depending only on $E$ and $Y$.
\end{proposition}
\begin{proof}
By Pisier's dual factorisation theorem \cite[Theorem~2.15]{Pisier1980}, $\nu(R)\le c_0\gamma_2^*(R)$ for every finite-rank $R\colon E\to Y$ provided that $E$ and $Y^*$ have cotype two. This holds by hypothesis and \Cref{lem:cotype}. The factorisation formula for $\gamma_2^*$ given just before \cite[Theorem~3.8]{Pisier1983} now yields
\begin{equation}\label{eq:pisier}
       \nu(VU)\le c_0\pi_2(U)\pi_2(V^*)
        \qquad (E\xrightarrow{U}H_0\xrightarrow{V}Y).
\end{equation}
The space $H_0$ here is any finite-dimensional Hilbert space. The constant $c_0$ depends only on the cotype two constants of $E$ and $Y^*$. We use the nuclear norm of $VU$ here, since the projective norm of the corresponding algebraic tensor can be larger.

We may suppose $S\ne0$. By Pietsch's factorisation theorem write $S=VA$, where $A\colon E\to H$, $V\colon H\to Y$, $H$ is Hilbert, $\pi_2(A)\le\pi_2(S)$ and $\|V\|\le1$. Indeed, for a dominating probability measure $\mu$ on $B_{E^*}$ take $Ax=\pi_2(S)(f\mapsto f(x))$ in $L_2(\mu)$ and $H=\overline{A[E]}$. Integration gives the bound on $\pi_2(A)$, and the domination inequality makes $Ax\mapsto Sx$ a contraction on $A[E]$.

The Schur property of $Y$ implies that $V$ is compact, as in the proof of \Cref{lem:dual}. Choose increasing finite-rank orthogonal projections $(P_l)_{l=1}^\infty$ on $H$ with $\|V-VP_l\|\to0$. Indeed, identify $H^*$ with $H$ and project onto the span of the union of finite $1/j$-nets for $V^*[B_{Y^*}]$ for $1\le j\le l$. Then $\|(I_H-P_l)V^*\|\le1/l$. Set $P_0=0$. For $l>k\ge0$ the difference $P=P_l-P_k$ is an orthogonal projection. Applying \Cref{eq:pisier} through $PH$ and using \Cref{lem:dual} gives
\[
   \nu(VP_l A-VP_k A)
   \le c_0\pi_2(PA)\pi_2((V|_{PH})^*)
   \le c_0 C\pi_2(A)\|VP\| .
\]
Since $\|VP\|\le\|V-VP_k\|$, the sequence $(VP_lA)_{l=1}^\infty$ is Cauchy in nuclear norm. Its operator norm limit is $S$, so completeness gives $S\in\N(E,Y)$. Taking $k=0$ and letting $l\to\infty$ gives the estimate with $c=c_0 C$.
\end{proof}

\begin{proof}[Completion of the proof of \Cref{thm:main}]
By \Cref{lem:schur} the real space $X$ has the Schur property, and by \Cref{lem:cotype} both $X$ and $X^*$ have cotype two. Given $T\in\B(X)$, choose $\lambda$ by \Cref{prop:summing}. Now \Cref{prop:nuclear} with $E=Y=X$ shows that $T-\lambda I_X$ is nuclear.

We pass to the complex field. For use in \Cref{sec:family} we consider two real Banach spaces $E$ and $F$. Equip the complexification $E_{\C}$ with the norm
\[
       \|x+iy\|=\sup_{t\in\R}\|x\cos t-y\sin t\|
       \qquad(x,y\in E),
\]
and similarly for $F_{\C}$. The underlying real space of $E_{\C}$ is isomorphic to $E\oplus E$. The real-part map identifies the underlying real space of $(E_{\C})^*$ isometrically with the real dual of $E_{\C}$. Thus the Schur property passes from $E$ to $E_{\C}$, and cotype two passes from $E$ and $E^*$ to $E_{\C}$ and $(E_{\C})^*$, respectively.

Every complex-linear operator $T\colon E_{\C}\to F_{\C}$ is determined by its restriction to $E$. Writing $Tx=Ux+iVx$ for $x\in E$, we have
\begin{equation}\label{eq:complex}
        T=U_{\C}+iV_{\C},\qquad U,V\in\B(E,F).
\end{equation}
The complexification of a real functional has the same norm, so complexifying a nuclear series term by term preserves nuclearity. In particular, if $U$ and $V$ are nuclear, so is $T$.

Take $E=F=X$. By the real case we may write $U=aI_X+N_1$ and $V=bI_X+N_2$ with $N_1,N_2$ nuclear. Then $T-(a+ib)I_{X_{\C}}=(N_1)_{\C}+i(N_2)_{\C}$ is nuclear, as required.
\end{proof}

\section[Proof of \Cref*{thm:family}]{Proof of \texorpdfstring{\Cref{thm:family}}{Theorem \getrefnumber{thm:family}}}\label{sec:family}
For operators on a single space we used \Cref{lem:trace}\labelcref{it:same} to estimate distances from a graph. For operators between distinct spaces we shall use \Cref{lem:trace}\labelcref{it:other} to estimate norms directly. We need every entry on a list for the domain to recur infinitely often at indices skipped in the construction of the target.

We carry out the real construction of \Cref{sec:construction} along the tree of finite binary sequences. Start with $E_1=\{0\}$ at the empty sequence. At each node of length $n\ge1$ perform stage $n$, starting with the space $E_n$ and the lists inherited from its predecessor. Pass the resulting space $E_{n+1}$ and the enlarged collection of lists to both successors.

Process the nodes in order of increasing length and lexicographically within each level. Use a single sequence of choices from \Cref{lem:AC}, assigning a different index to each quotient step in the order in which the steps are performed. This is possible since each node involves only finitely many steps and $d_j$ is known before the data at index $j$ are chosen.

For $\alpha\in\D$ let $X_\alpha$ be the completion of the union along the branch $\alpha$. The indices increase along the branch and each entry on each list recurs infinitely often. Thus $X_\alpha$ has all the properties in \Cref{thm:main}.

Fix distinct branches $\alpha,\beta$ and an operator $T\colon X_\alpha\to X_\beta$. Let $D\colon\ellh d\to X_\alpha$ be one of the additional contractions on a list for $\alpha$. The branches may share the list on which $D$ first appears. However, every repetition of $D$ on $\alpha$ after the branches separate takes place at a node which does not lie on $\beta$. Its index is therefore skipped by $\beta$. By \Cref{lem:trace}\labelcref{it:other} we have
\[
   \Big|\sum_{a=1}^d f_a(TDe_a)\Big|\le K\|T\|
   \quad\text{whenever } f_1,\ldots,f_d\in X_\beta^*,
       \quad\sum_{a=1}^d\|f_a\|^2\le1.
\]
Taking the supremum over the functionals gives
\[
       \Big(\sum_{a=1}^d\|TDe_a\|^2\Big)^{1/2}\le K\|T\|.
\]
For fixed $d$ the additional contractions are dense in the unit ball of $\B(\ellh d,X_\alpha)$. Hence $\pi_2(T)\le K\|T\|$. Since $X_\alpha$ has cotype two, \Cref{prop:nuclear} with $E=X_\alpha$ and $Y=X_\beta$ shows that $T$ is nuclear.

Finally, take the complexifications of the spaces $X_\alpha$. For $\alpha\ne\beta$ the two real operators in \Cref{eq:complex} are nuclear by the preceding argument. Thus every operator from $(X_\alpha)_{\C}$ to $(X_\beta)_{\C}$ is nuclear. The remaining properties pass to the complexifications as in the proof of \Cref{thm:main}.\qed

\section{Consequences of the scalar-plus-nuclear property}\label{sec:conseq}
Throughout this section $X$ is a separable infinite-dimensional Banach space with the scalar-plus-nuclear property. Ideals are two-sided and need not be closed. We first show that all non-zero proper ideals of $\B(X)$ have the same closure. We then study the algebraic powers of $\N(X)$ and the ideals lying between them.

\subsection{Closed ideals and approximation}
Write $\chi(T)$ for the unique scalar such that $T-\chi(T)I_X$ is nuclear. Uniqueness follows from the non-compactness of $I_X$.

\begin{proposition}
\leavevmode\phantomsection\label{prop:ideals}%
We have $\A(X)=\K(X)=\N(X)$, and every non-zero proper ideal of $\B(X)$ has closure $\N(X)$. In particular, $\N(X)$ is the unique non-zero proper closed ideal of $\B(X)$. For some $C_X>0$,
\[
       \nu(T-\chi(T)I_X)\le C_X\|T\|\qquad(T\in\B(X)).
\]
Moreover, $X$ fails the compact approximation property.
\end{proposition}
\begin{proof}
Since $\N(X)$ has codimension one in $\B(X)$, the inclusions $\N(X)\subseteq\A(X)\subseteq\K(X)\subsetneq\B(X)$ give the asserted equalities. Every non-zero proper ideal contains $\F(X)$ and is disjoint from the open set of invertible operators, so its closure is $\N(X)$.

By the open mapping theorem there is an $a>0$ such that $\nu(S)\le a\|S\|$ for all $S\in\N(X)$. Since $\chi$ is a character of norm one, we may take $C_X=2a$.

If $X$ had the compact approximation property, it would have the approximation property since $\K(X)=\A(X)$. Grothendieck's trace criterion \cite[Chapter~I, Appendix~2]{Grothendieck1952} would then give $|\tr P|\le\nu(P)$ for every finite-rank operator $P$.

For each $d$, Dvoretzky's theorem \cite{Dvoretzky1961} gives an embedding $J\colon\ellh d\to X$ with $\|J\|\|J^{-1}\|\le2$. Extending the coordinates of $J^{-1}$ by Hahn--Banach gives a projection $P$ onto $\ran J$ with $\|P\|\le2\sqrt d$. Hence
\[
              d=\tr P\le\nu(P)\le2a\sqrt d,
\]
a contradiction for large $d$.
\end{proof}

In particular, $X$ admits no finite-dimensional decomposition and hence no Schauder basis, since the partial sum projections would converge to $I_X$ uniformly on compact sets.

Every projection $P$ on $X$ has finite rank or finite corank since $\chi(P)\in\{0,1\}$. The bound $2\sqrt d$ in the proof of \Cref{prop:ideals} has the correct order, as in Pisier's examples \cite[Corollary~3.5]{Pisier1983}. Indeed, if $\rank P=d$, composing a nuclear series for $P$ on the left by $P$ and taking the trace on $\ran P$ gives
\[
              d=\tr(P^2)\le\|P\|\nu(P)\le a\|P\|^2,
              \qquad\text{so}\qquad \|P\|\ge\sqrt{d/a},
\]
where $a$ is as in the proof of \Cref{prop:ideals}.

\subsection{Eigenvalues and algebraic powers}
For an algebra $A$, write $A^r$ for the span of products of $r$ elements of $A$. Willis \cite[Question~6.5]{Willis2018} asked whether $\K(E)^2\ne\K(E)$ or $\A(E)^2\ne\A(E)$ can occur for a Banach space $E$. Pisier \cite[Theorem~1]{Pisier2000} showed that even the multiplication map $\A(E)\widehat\otimes_\pi\A(E)\to\A(E)$ need not be onto. The existence of a Banach space $E$ for which $\K(E)^2\ne\K(E)$ also follows immediately from de~Feo \cite[Theorem~1(i)]{deFeo2026} and can be deduced from the construction of Aznay and Chabbabi \cite[Theorem~3.1]{AznayChabbabi2026}.

Dales and Jarchow \cite[Theorem~3.5]{DalesJarchow1994} proved that $\N(E)^2$ has infinite codimension in $\N(E)$ for every infinite-dimensional complex Banach space $E$. For real $E$, taking real and imaginary parts of nuclear series shows that $\N(E_{\C})$ and its square are the complexifications of $\N(E)$ and $\N(E)^2$, respectively.

Together with \Cref{prop:ideals}, this shows that $\N(X)^2$ has infinite codimension in $\N(X)$, so both inequalities hold for $E=X$. In particular, $\N(X)$ is not $H$-unital, since $H$-unitality requires $\N(X)^2=\N(X)$ (see Willis \cite[Question~6.4]{Willis2018}).

To distinguish successive powers of $\N(X)$ we use the summability of eigenvalues, passing to the complexification when $X$ is real.

\begin{lemma}
\leavevmode\phantomsection\label{lem:spectrum}%
Let $E$ be a complex Banach space and $r\in\mathbb N$. The non-zero eigenvalues of an operator in $\N(E)^r$, counted with algebraic multiplicity, belong to $\ell_{2/r}$.
\end{lemma}
\begin{proof}
The case $r=1$ is due to Grothendieck \cite[Corollary~1 to Theorem~8]{Grothendieck1952}. Suppose that $r\ge2$ and write
\[
       T=\sum_{j=1}^m T_{1j}\cdots T_{rj},\qquad T_{ij}\in\N(E).
\]
Passing to the direct sum $E^m$, we can write this sum as a single product
\[
       T=\begin{pmatrix}T_{11}&\cdots&T_{1m}\end{pmatrix}
       \left(\prod_{i=2}^{r-1}\operatorname{diag}(T_{i1},\ldots,T_{im})\right)
       \begin{pmatrix}T_{r1}\\ \vdots\\ T_{rm}\end{pmatrix},
\]
where the middle product is omitted when $r=2$. Each of the $r$ factors is nuclear and hence absolutely $2$-summing. The assertion now follows from Johnson, K\"onig, Maurey and Retherford \cite[Proposition~2.2]{JKMR1979}.
\end{proof}

Thus the eigenvalues of a compact operator on $X$ are square summable, and those of an operator in $\N(X)^2$ are absolutely summable. How can we construct a nuclear operator on $X$ whose eigenvalues fail to be absolutely summable?

The projections in the proof of \Cref{prop:ideals} suggest how to proceed. If $P$ is a projection of rank $d$ with $\|P\|\le 2\sqrt d$, then $d^{-1/2}P$ has norm at most two, yet its non-zero eigenvalues have sum $\sqrt d$. Taking projections of rapidly increasing ranks makes the exponent in \Cref{lem:spectrum} sharp for all powers of a single operator.

Recall that a family of infinite subsets of $\mathbb N$ is \emph{almost disjoint} if any two distinct members have finite intersection.

\begin{theorem}
\leavevmode\phantomsection\label{thm:powers}%
For every $r\in\mathbb N$ we have
\[
       \dim(\N(X)^r/\N(X)^{r+1})=\cfrak=2^{\aleph_0},
\]
where the dimension is algebraic. Moreover, there is a single $S\in\N(X)$ such that, for every $r$, the non-zero eigenvalues of $S^r$ belong to no $\ell_p$ with $0<p<2/r$. In particular, $S^r\in\N(X)^r\setminus\N(X)^{r+1}$ for every $r$.
\end{theorem}
\begin{proof}
In the real case we may apply \Cref{lem:spectrum} since complexification preserves products and nuclearity.

Put $d_j=2^{j^2}$ for $j\ge1$. We first construct projections $P_j$ of rank $d_j$ such that
\[
       P_iP_j=0\quad(i\ne j),\qquad \|P_j\|\le 2\sqrt{2d_j}.
\]
Suppose that $P_1,\ldots,P_{j-1}$ have been constructed and put $F=\sum_{i<j}\ran P_i$ and $Z=\bigcap_{i<j}\ker P_i$. As in the proof of \Cref{prop:ideals}, applying Dvoretzky's theorem in $Z$ and extending the coordinate functionals to $X$ by Hahn--Banach gives operators
\[
       J\colon\ellh{2d_j}\to Z,\qquad R\colon X\to\ellh{2d_j},
       \qquad RJ=I,\qquad \|J\|\|R\|\le 2\sqrt{2d_j}.
\]
Since $\dim R[F]\le\sum_{i<j}d_i<d_j$, we can choose an orthogonal projection $Q$ of rank $d_j$ on $\ellh{2d_j}$ which vanishes on $R[F]$. Then $P_j=JQR$ is a projection of rank $d_j$ with the required norm bound. It vanishes on $F$ and has range in $Z$.

For $M\subseteq\mathbb N$ define
\[
           S_M=\sum_{j\in M} t_j P_j,\qquad
           t_j=2^{-j}d_j^{-1/2}.
\]
Since $\|t_jP_j\|\le 2\sqrt2\cdot 2^{-j}$, the series converges in operator norm to a compact operator. For $j\in M$ its restriction to $\ran P_j$ is $t_j I_{\ran P_j}$. For every $0<p<2/r$,
\begin{equation}\label{eq:sharp}
         d_j t_j^{rp}=2^{j^2(1-rp/2)-jrp}\longrightarrow\infty .
\end{equation}
Take $S=S_{\mathbb N}$. The eigenvalue $t_j^r$ of $S^r$ occurs at least $d_j$ times. Hence \Cref{eq:sharp} rules out $p$-summability for every $0<p<2/r$. In particular, taking $p=2/(r+1)$ and applying \Cref{lem:spectrum} gives $S^r\notin\N(X)^{r+1}$.

Choose an almost disjoint family $\mathcal M$ of cardinality $\cfrak$ on $\mathbb N$. We claim that the cosets of $S_M^r$, $M\in\mathcal M$, are linearly independent modulo $\N(X)^{r+1}$. In a non-trivial finite linear combination choose a term with non-zero coefficient $a$. Infinitely many indices $j$ belong to its set and to none of the other sets occurring in the combination. On the corresponding ranges the combination acts as $a t_j^r I_{\ran P_j}$. By \Cref{eq:sharp} with $p=2/(r+1)$ and \Cref{lem:spectrum}, it does not belong to $\N(X)^{r+1}$. This proves the lower bound. The upper bound follows from $|\B(X)|=\cfrak$, since each operator is determined by its values on a countable dense set.
\end{proof}

\subsection{Algebraic ideals}
Pietsch~\cite[item~(6)]{Pietsch2015} asked how many operator ideals there are on the separable infinite-dimensional Hilbert space. For algebraic two-sided ideals the answer is $2^{\cfrak}$. The same holds for every separable infinite-dimensional Banach space, a fact which appears not to have been recorded in this generality.

\begin{proposition}
\leavevmode\phantomsection\label{prop:algebraicideals}%
Let $E$ be a separable infinite-dimensional Banach space. Then $\B(E)$ has exactly $2^{\cfrak}$ (non-closed) algebraic two-sided ideals, even if we count only those $\mathcal I$ satisfying
\[
       \F(E)\subsetneq\mathcal I\subsetneq\A(E).
\]
\end{proposition}
\begin{proof}
The upper bound follows from $|\B(E)|=\cfrak$. For the lower bound, which does not require separability, we adapt an argument used by Johnson and Schechtman \cite[proofs of Proposition~2.1 and Corollary~2.3]{JohnsonSchechtman2021} to distinguish closed ideals.

The projections $P_j$ in the proof of \Cref{thm:powers} can be constructed on $E$. We use the same $d_j$, $t_j$ and $S_M$. To control the tails of the series, we now take the almost disjoint family $\mathcal M$ of cardinality $\cfrak$ on $D=\{2^{2^k}:k\in\mathbb N\}$.

We claim that no $S_M$ belongs to the ideal generated by the others. Otherwise, for some $M\in\mathcal M$,
\[
   S_M=\sum_{i=1}^n A_i S_{M_i} B_i,\qquad
   A_i,B_i\in\B(E),\quad M_i\in\mathcal M\setminus\{M\}.
\]
The set $L=M\setminus\bigcup_{i=1}^n M_i$ is infinite. For $j\in L$, let $R_j$ be the right-hand side with each $S_{M_i}$ truncated to indices $k<j$. The omitted indices are at least $j^2$, the successor of $j$ in $D$. Since $\|t_kP_k\|\le 2\sqrt2\cdot 2^{-k}$, we obtain
\[
   \rank R_j\le n\sum_{k<j}d_k=o(d_j),\qquad
   \|S_M-R_j\|\le C\sum_{k\ge j^2}2^{-k}=o(t_j),
\]
as $j\to\infty$ in $L$, where $C=2\sqrt2\sum_{i=1}^n\|A_i\|\|B_i\|$. For large $j\in L$ there is a unit vector $x\in\ran P_j\cap\ker R_j$. Then $(S_M-R_j)x=t_jx$, a contradiction.

Thus the $2^{\cfrak}$ non-empty proper subfamilies of $\{S_M:M\in\mathcal M\}$ generate distinct algebraic ideals. Each $S_M$ is a norm limit of finite-rank operators and has infinite rank since it acts as $t_j I$ on $\ran P_j$ for every $j\in M$. Each of these ideals therefore strictly contains $\F(E)$ and is contained in $\A(E)$. The latter inclusion is strict since the ideal omits at least one $S_M$.
\end{proof}

We return to the powers of $\N(X)$ considered in \Cref{thm:powers}.

\begin{corollary}
\leavevmode\phantomsection\label{cor:manyideals}%
Let $r\in\mathbb N$. Every linear subspace $\mathcal I$ satisfying
\[
       \N(X)^{r+1}\subseteq\mathcal I\subseteq\N(X)^r
\]
is a two-sided ideal of $\B(X)$.
\end{corollary}
\begin{proof}
Since $T-\chi(T)I_X\in\N(X)$ for every $T\in\B(X)$, both left and right multiplication by $T$ act on $\N(X)^r/\N(X)^{r+1}$ as multiplication by $\chi(T)$.
\end{proof}

\subsection{Point derivations and finite-dimensional representations}
Dales and Jarchow \cite[Theorem~3.5]{DalesJarchow1994} also proved the existence of discontinuous point derivations on the algebra of nuclear operators. Here $\B(X)$ is the unitisation of $\N(X)$, and the quotient $\N(X)/\N(X)^2$ describes all point derivations at $\chi$. Recall that a point derivation at $\chi$ is a linear functional $D$ on $\B(X)$ satisfying
\[
           D(UV)=\chi(U)D(V)+D(U)\chi(V)\qquad(U,V\in\B(X)).
\]

\begin{corollary}
\leavevmode\phantomsection\label{cor:derivation}%
There exist non-zero point derivations at $\chi$, and every such derivation is discontinuous.
\end{corollary}
\begin{proof}
The defining identity forces $D(I_X)=0$ and $D|_{\N(X)^2}=0$. Conversely, for any linear functional $f$ on $\N(X)/\N(X)^2$ the formula
\[
       D(\lambda I_X+S)=f(S+\N(X)^2)\qquad(\lambda\in\field,\ S\in\N(X))
\]
defines a point derivation at $\chi$, as is seen by multiplying out two such operators. By \Cref{thm:powers} we may choose $f\ne0$. Since $\N(X)^2$ is dense in $\N(X)$ by \Cref{prop:ideals}, every continuous point derivation at $\chi$ vanishes.
\end{proof}

Even in dimension two, this yields a distinction between algebraic and continuous representations of $\B(X)$.

\begin{corollary}\label{cor:representations}
For every $n\in\mathbb N$, each continuous unital algebra homomorphism $\Phi\colon\B(X)\to M_n(\field)$ is given by $\Phi(T)=\chi(T)I_n$. There is, however, a discontinuous unital algebra homomorphism of $\B(X)$ onto the two-dimensional algebra
\[
       \left\{\begin{pmatrix}\lambda&\mu\\0&\lambda\end{pmatrix}:
               \lambda,\mu\in\field\right\}.
\]
\end{corollary}
\begin{proof}
As $\B(X)$ is infinite-dimensional, the kernel of $\Phi$ is non-zero. It is closed by continuity and proper since $\Phi$ is unital. Thus $\ker\Phi=\N(X)$ by \Cref{prop:ideals}, giving the stated formula.

Now take a non-zero point derivation $D$ as in \Cref{cor:derivation}. The point derivation identity says precisely that the map
\[
       T\longmapsto\begin{pmatrix}\chi(T)&D(T)\\0&\chi(T)\end{pmatrix}
\]
is multiplicative. It is unital since $D(I_X)=0$, and discontinuous since $D$ is discontinuous. Its range contains the identity and the matrix unit $E_{12}$, since we can choose $S\in\N(X)$ with $D(S)=1$.
\end{proof}

\subsection{Commutators}
Let $\mathcal C$ be the linear span of the commutators $[U,V]=UV-VU$ with $U,V\in\B(X)$. Since the scalar parts cancel, $\mathcal C\subseteq\N(X)^2$. Which finite-rank operators belong to $\mathcal C$?

\begin{proposition}\label{prop:comm}
A finite-rank operator on $X$ is a finite sum of commutators of operators on $X$ if and only if its trace is zero. In particular, a rank-one projection is not a sum of commutators.
\end{proposition}
\begin{proof}
Fix $u\in X$ and $g\in X^*$ with $g(u)=1$. For $f\in X^*$ and $x\in X$,
\[
       f\otimes x=[g\otimes x,f\otimes u]+f(x)g\otimes u .
\]
Summing this identity gives the sufficiency.

Conversely, suppose that $S=\sum_{i=1}^n[U_i,V_i]$ has finite rank. Subtracting scalar multiples of $I_X$, we may assume that $U_i,V_i\in\N(X)$. The operator
\[
       X\to X^{2n},\qquad x\mapsto(U_1x,V_1x,\ldots,U_nx,V_nx)
\]
is nuclear and hence absolutely $2$-summing. By Pietsch's factorisation theorem we may write $U_i=B_iA$ and $V_i=C_iA$, where $A\colon X\to H$ is absolutely $2$-summing and has dense range in a Hilbert space $H$.

Put $B=\sum_{i=1}^n(B_iAC_i-C_iAB_i)$. Then $S=BA$. Since $A[X]$ is dense in $H$ and $S[X]$ is finite-dimensional, $B[H]\subseteq\overline{BA[X]}=S[X]$. Thus $B$ has finite rank. As $AB_i$ and $AC_i$ are Hilbert--Schmidt, we obtain
\[
       \tr S=\tr(BA)=\tr(AB)=\sum_{i=1}^n\tr[AB_i,AC_i]=0.\qedhere
\]
\end{proof}

A rank-one projection is nevertheless a norm limit of finite sums of commutators.

\begin{corollary}
\leavevmode\phantomsection\label{cor:commclosure}%
We have $\overline{\mathcal C}=\N(X)$ and $\dim(\N(X)/\mathcal C)=\cfrak$.
\end{corollary}
\begin{proof}
The projections in the proof of \Cref{prop:ideals} have trace $d$ and norm at most $2\sqrt d$, so the trace is discontinuous on $\F(X)$ in the operator norm. Its kernel is therefore dense in $\F(X)$, and \Cref{prop:comm} gives $\overline{\mathcal C}=\N(X)$.

Since $\mathcal C\subseteq\N(X)^2$, the quotient $\N(X)/\mathcal C$ maps onto $\N(X)/\N(X)^2$. Thus \Cref{thm:powers} gives $\cfrak\le\dim(\N(X)/\mathcal C)\le|\B(X)|=\cfrak$.
\end{proof}

\end{document}